\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\usepackage{tikz}
\definecolor{ink}{RGB}{20,64,79}
\newcommand{\runningtitle}{Projective Critical Spectra of Algebra Generation}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Projective Critical Spectra of Algebra Generation},
  pdfsubject={Cubic realizations and an obstruction from curves},
  pdfkeywords={Algebra length, multilinear identities, critical classes, projective varieties, section multiplication}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\nolinkurl{#1}}}}
\newcommand{\CC}{\mathcal C}
\newcommand{\UU}{\mathcal U}
\newcommand{\VV}{\mathcal V}
\newcommand{\EE}{\mathcal E}
\newcommand{\PP}{\mathcal P}
\newcommand{\WW}{\mathcal W}

\newcommand{\OO}{\mathcal O}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\FF}{\mathbb F}
\newcommand{\Prj}{\mathbb P}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Id}{\operatorname{Id}}

\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ot}{\otimes}
\begin{document}
\title{\textbf{Projective Critical Spectra\\[3pt] of Algebra Generation}}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle

\begin{abstract}
A critical core is a minimal subclass defined by multilinear identities that retains the exponential rate of maximal generation length. Over any algebraically closed field of characteristic zero we construct two classes with identical length profiles and isomorphic multilinear quotients as symmetric group modules in every degree. One class is critical while the other has an elliptic curve of critical cores. At rate one the examples use three bilinear products and identities of degree at most four. Given a projective algebraic set $X$ over a field $K$ and a rational $0<\theta\le1$, we also construct a class defined by finitely many cubic identities. If $X(K)$ is nonempty, its Zariski space is homeomorphic to the space of critical cores, and each core has least basis degree four. The rate of the presented class is $\theta/e$, where $e$ is the least degree of a finite extension with a point of $X$. If no such extension exists, lengths are bounded. The proofs use dimension estimates along paths in product trees and multiplication of sections on curves.
\end{abstract}

\noindent\textbf{Keywords.} Generation length, multilinear identities, critical cores, projective varieties, section rings.

\section{What do the numerical invariants determine?}\label{sec:intro}

How much of a class of algebras can one recover from its length function? Suppose that for every dimension bound and every dimension of the generating space we know the longest product needed in the worst case to span an algebra. Suppose we also know, in each degree, the dimension of the space of multilinear words modulo identities. Can we tell whether every proper restriction by multilinear identities lowers the exponential rate of generation length?

The answer is negative even for three bilinear products. Over an algebraically closed field of characteristic zero we give two examples for which, at excess dimension $B$, the maximal length is $2^B$ and one generator attains it. Their first five multilinear codimensions are
\[
 1,\quad 3,\quad 18,\quad 117,\quad 900 .
\]
Even the representations obtained by permuting the variables agree up to isomorphism in every degree. Yet one class loses rate under every proper identity restriction, and the other contains a different minimal class of the same rate for each point of an elliptic curve. Example~\ref{ex:witness} distinguishes the two classes with just three variables.

\subsection{Lengths, classes and the topology}

Fix a field $K$ and a nonempty finite signature of bilinear products, without constants. A word is a planar full binary tree with a product at each internal vertex and a variable at each leaf. Its degree is the number of leaves. A multilinear identity is $f=0$, where each term of $f$ uses the same $n\ge2$ named variables once each. Inputs may coincide.

A \emph{class} consists of all finite-dimensional $K$-algebras satisfying a specified, possibly infinite set of such identities. Subclasses have the same signature and are also defined by multilinear identities. The class generated by a family of algebras consists of the models of their common multilinear identities. Subalgebras, quotients and finite direct products preserve the identities. Unless stated otherwise, basis and degree of a basis refer to defining multilinear identities and their maximum degree.

Let a subspace $S$ generate $A$, with $k=\dim S\ge1$. Write $L(A,S)$ for the least $d$ such that words of degree at most $d$ on $S$ span $A$. The \emph{excess} is $\dim A-k$. For integers $N\ge k\ge1$ and $B\ge0$ put
\begin{align*}
 \Lambda_\VV(N,k)&=\max\{L(A,S):A\in\VV,\ \dim A\le N,\ \dim S=k\},\\
 M_\VV(B)&=\max\{L(A,S):A\in\VV,\ \dim A-\dim S\le B\},\\
 k_\VV(B)&=\min\{k\ge1:\Lambda_\VV(k+B,k)=M_\VV(B)\}.
\end{align*}
Both maxima range over generated pairs in the class $\VV$. The full two-variable profile $\Lambda_\VV$ determines both $M_\VV(B)=\max_{k\ge1}\Lambda_\VV(k+B,k)$ and the least generator dimension $k_\VV(B)$ attaining it. The rate and the multilinear codimensions are
\[
 \sigma(\VV)=\lim_{B\to\infty}\frac{\log_2 M_\VV(B)}{B},
 \qquad c_n(\VV)=\dim_K\bigl(F_n/\Id_n(\VV)\bigr),
\]
where $F_n$ has as basis all words on $n$ distinct named variables, each used once, and $\Id_n$ is its subspace of identities. Permuting the names gives a $K[S_n]$-module
\[
 \mathcal M_n(\VV)=F_n/\Id_n(\VV).
\]
We take $\Id_1=0$, so $c_1=1$. In characteristic zero the character of this module is called a cocharacter, as in associative PI theory \cite{Regev}. Section~\ref{sec:chains} verifies existence of the limit.

For a class $\VV$ of rate $\theta>0$, a \emph{critical core} is an inclusion-minimal subclass of rate $\theta$. The class is \emph{critical} if it is itself such a core. Give the set $\Spec_\theta(\VV)$ of cores the topology with closed subbasis
\begin{equation}\label{eq:top}
 Z(\WW)=\{\CC\in\Spec_\theta(\VV):\CC\subseteq\WW\},\qquad \WW\subseteq\VV\text{ a subclass}.
\end{equation}
Equivalently, we can use failure of individual identities as an open subbasis. In fact \eqref{eq:top} gives all closed sets \cite[Proposition 2.5]{Li4}. We verify this directly for the projective realizations. We call this the \emph{intrinsic} topology. Allowing both validity and failure as open tests gives the finer full-theory topology.

\subsection{Main results}

A projective algebraic set $X$ over $K$ is specified by finitely many homogeneous equations over $K$. We keep the equations fixed when passing to an extension $F/K$, and write $X(F)$ for the projective solutions over $F$. Write $e_K(X)$ for the least $[F:K]$ over finite extensions with $X(F)\ne\varnothing$. Include inseparable extensions. Put $e_K(X)=\infty$ if $X$ has no point over an algebraic closure, and set $\theta/\infty=0$. Each $\overline K$-point has coordinates in a finite extension.

\begin{theorem}[Cubic realization]\label{th:main}
Let $X$ be a projective algebraic set over $K$, and let $\theta=p/q\in(0,1]$ be rational in lowest terms. There is a finite list of cubic multilinear identities in finitely many bilinear products whose class $\PP$ has rate
\begin{equation}\label{eq:arith}
 \sigma(\PP)=\theta/e_K(X).
\end{equation}
If $e_K(X)=\infty$, lengths are bounded. If $X(K)\ne\varnothing$, there is a homeomorphism
\[
 X(K)_{\rm Zar}\ \longrightarrow\ \Spec_\theta(\PP),\qquad x\longmapsto\CC_x .
\]
In this case each $\CC_x$ has least basis degree four, and every subclass $\UU\subseteq\PP$ of rate $\theta$, including $\PP$, satisfies
\begin{equation}\label{eq:ceil}
 \Lambda_\UU(k+B,k)=M_\UU(B)=2^{\ceil{\theta B}},
 \qquad k_\UU(B)=1.
\end{equation}
The length in \eqref{eq:ceil} is attained with $\dim A=k+B$ for every $k\ge1$ and $B\ge0$. The same list works over every field extension, with the point set and the least extension degree computed over the new ground field.
\end{theorem}

The topology here is the Zariski topology on rational points. For example, a projective line over an infinite field gives an infinite cofinite space. The full-theory topology on the very same cores is discrete.

\begin{theorem}[Equal profiles and isomorphic multilinear quotients]\label{th:pair}
Over every algebraically closed field of characteristic zero and for every rational $0<\theta\le1$, there exist classes $\VV$ and $\WW$ in the same signature satisfying \eqref{eq:ceil} with
\[
 \mathcal M_n(\VV)\cong\mathcal M_n(\WW)\quad\text{as } K[S_n]\text{-modules for every }n\ge1 .
\]
In particular all their multilinear codimensions agree. Each class has least basis degree four. One is critical, while the other has critical spectrum homeomorphic to the Zariski space of an elliptic curve. Three products suffice when $\theta=1$.
\end{theorem}

The isomorphisms compare the abstract modules one degree at a time. They need not respect substitutions of words, nor identify the two kernels inside $F_n$. Equality of all the kernels would force equality of the two classes.

The rational-point assertion in Theorem~\ref{th:main} uses only chains with a fixed coefficient line. For Theorem~\ref{th:pair} we move the line by an automorphism. A permutation module formula explains why the multilinear quotients lose all dependence on this motion. The last section gives one integral list of degree at most four. Over $\overline{\FF}_\ell$ it retains $M(B)=2^B$ at almost all primes $\ell$ while the least basis degrees of all cores tend to infinity.

\subsection{Related work}

The length of a nonassociative algebra has been studied by Guterman and Kudryavtsev \cite{GK}. We use the generated-pair and critical-class framework of \cite{Li1,Li2,Li4}. The constant chains on a projective line and the distinction between the two topologies already appear in \cite[Example 6.4]{Li4}. Here we start with a finite cubic list, allow an arbitrary projective locus and rational rate, and determine the effect of a missing rational point. In a different growth problem, Giambruno and Zaicev \cite{GZ} study minimal varieties for exponential growth of polynomial codimensions. Here minimality refers to the rate of generation length. The codimensions are separate data used to test whether that minimality can be recognized.

There are several routes from algebra to projective geometry. Reineke \cite{Reineke} realizes projective varieties as quiver Grassmannians. Multilinearized relations and graphs of automorphisms occur in the theory of point modules \cite{ATV}. Our points parametrize entire minimal identity classes, so one must also exclude minimal classes coming from arbitrary finite-dimensional models outside the proposed family. Section~\ref{sec:chains} does this by recovering long chains from nearly extremal models.

The graded pairings used in Section~\ref{sec:degree} are the classical pairings of apolar algebras \cite{IK}. In the curve construction a product with one internal vertex per depth gives a twisted product of sections as in Artin and Van den Bergh \cite{AV}. Elliptic examples of such rings, including their quadratic relations, are discussed in \cite{Pol}. A branching tree may have several factors at a given depth. We prove a local generation statement for the kernels on these trees, and then implement it by identities in the original signature.

\section{Recovering chains from the growth rate}\label{sec:chains}

\subsection{Grading and coordinate rules}

Write $F_{\le j}(A,S)$ for the span of words of degree at most $j$ and set $F_{\le0}=0$. The associated graded algebra $G=\gr_F A$ is generated by $G_1=S$ and has top occupied degree $L(A,S)$. It satisfies all the multilinear identities of $A$. Indeed every term on homogeneous inputs has the same total degree, and taking the corresponding component of the identity on lifts gives the identity in $G$.

For completeness, in each degree above one take a basis among products of earlier homogeneous basis vectors. List these $b=\dim A-k$ vectors in order of nondecreasing degrees $b_1',\ldots,b_b'$, and put $b_0'=1$. Then $b'_j\le 2b'_{j-1}$, so $M(B)\le2^B$. The span of the vectors after position $j$ is an ideal, even if the cut splits a homogeneous component, since products strictly increase degree. The quotient has excess $j$ and top degree $b'_j$, so $b'_j\le M(j)$. Adjoining the first $j$ vectors to the original generators of $G$ gives excess $b-j$. Words of degree at most $M(b-j)$ in the enlarged subspace span $G$ and have old degree at most $b'_j M(b-j)$. For $b\le B+C$ take $j=\min(b,B)$ to get $M(B+C)\le M(B)M(C)$. Fekete's lemma proves existence of the rate. All classes contain the zero-product spaces.

Fix positive integers $a_i$ indexed by phases $i\in\ZZ/p\ZZ$. Write $\bar a=p^{-1}\sum_i a_i$ and $\theta=1/\bar a$. The choice for a prescribed reduced fraction $p/q$ will be
\begin{equation}\label{eq:width}
 a_i=\floor{(i+1)q/p}-\floor{iq/p}.
\end{equation}
For $s\ge1$ use the $s\sum_i a_{i+1}a_i^2$ operations
\[
 \mu^\ell_{i;u,v,w},\qquad
 1\le u\le a_{i+1},\quad 1\le v,w\le a_i,\quad 1\le\ell\le s .
\]
The indices encode two inputs of phase $i$ at coordinates $v,w$ and output coordinate $u$ of phase $i+1$. These are labels of products. No grading or specified coordinate spaces are assumed on a model. We call $\ell$ the tag. The following rules enforce this convention on internal edges of words. We impose them in \emph{both} input slots, for all indices and tags. The left-slot formulas are
\begin{align}
 \mu^\ell_{i;u,v,w}(\mu^m_{j;b,c,d}(x,y),z)&=0
 &&\text{if } j+1\ne i\text{ or } b\ne v,\label{eq:zero}\\
 \mu^\ell_{i;u,v,w}(\mu^m_{i-1;v,c,d}(x,y),z)
 &=\mu^\ell_{i;u,v',w}(\mu^m_{i-1;v',c,d}(x,y),z).\label{eq:change}
\end{align}
In the right slot the inner output must match $w$, and the simultaneous change affects $w$. Let $\EE(a,s)$ be the class defined by these cubic identities. Call a tree coherent if each internal edge matches.

A phase $t$ and projective points $z_0,\ldots,z_{h-1}\in\Prj^{s-1}(K)$ specify a chain $D(t;z_0,\ldots,z_{h-1})$ of height $h\ge1$. Its levels $V_j=K^{a_{t+j}}$ have basis $e_{j,u}$ and degree $2^j$, for $0\le j\le h$. With lifts $\widehat z_j\ne0$ the only possibly nonzero basis products are
\begin{equation}\label{eq:table}
 \mu^\ell_{t+j;u,v,w}(e_{j,v},e_{j,w})=\widehat z_{j,\ell}\, e_{j+1,u}
 \qquad (0\le j<h).
\end{equation}
Rescaling the lift at each step is absorbed by rescaling successive levels, starting at the bottom. These chains lie in $\EE(a,s)$. Any interval of levels is a subquotient, obtained by truncating above the interval and keeping its levels. A single bottom vector $e_{0,1}$ generates the subalgebra consisting of its line and all higher levels. We can further quotient the top onto one coordinate. The resulting length is $2^h$ and the excess is
\begin{equation}\label{eq:cost}
 1+\sum_{j=1}^{h-1}a_{t+j}.
\end{equation}

\begin{example}\label{ex:width}
For $\theta=2/3$, the widths are $1,2$. Starting at phase $1$ gives interior widths $1,2,1,2,\ldots$. The least costs for heights $1,2,3,4$ are $1,2,4,5$. At height three one can use a bottom line, an intermediate line, an intermediate plane and a top line, giving length eight in dimension five.
\end{example}

\subsection{The path argument}

\begin{theorem}[Chain recovery]\label{th:rigidity}
Let $H_a(B)$ be the greatest feasible height in \eqref{eq:cost} over all phases, allowing height zero at cost zero. Then
\[
 \Lambda_{\EE(a,s)}(k+B,k)=M_{\EE(a,s)}(B)=2^{H_a(B)}.
\]
A subclass $\UU$ of $\EE(a,s)$ has rate $\theta$ if and only if it contains chains \eqref{eq:table} of arbitrarily large height. In fact such chains occur as subquotients of the associated gradings of any sequence of generated pairs in $\EE(a,s)$ with excess $b\to\infty$ and $\log_2 L=\theta b+o(b)$.
\end{theorem}

\begin{proof}
In the associated grading take a nonzero top word on degree-one inputs. At each vertex descend to a child with at least as many leaves as the other. Read this path from the leaf up, writing
\[
 1=b_0<b_1<\cdots<b_h=L,\qquad b_j\le2b_{j-1}.
\]
Length one needs no argument. Let $t$ be the first input phase on the path. At step $j$ with $1\le j<h$, change only the output coordinate of the path subtree to $u$, obtaining $v_{j,u}\in G_{b_j}$. Test these vectors by the next operation on the path, keeping the other input fixed and requesting coordinate $z$ in the path slot. By \eqref{eq:zero}--\eqref{eq:change} the result is the original nonzero parent value for $u=z$ and zero otherwise. Consequently
\begin{equation}\label{eq:forced}
 \dim G_{b_j}\ge a_{t+j}\quad(1\le j<h),\qquad
 b\ge 1+\sum_{j=1}^{h-1}a_{t+j},\qquad L\le2^h .
\end{equation}
The chain quotients above give equality at the optimal height. In fact the entire budget can be used. For $B\ge1$ choose $h=H_a(B)$ and a feasible phase $t$. If the cost in \eqref{eq:cost} is $c$, maximality gives $c\le B<c+a_{t+h}$, the latter being the cost of height $h+1$ at $t$. Retain $1+B-c$ coordinates of the top level and the one-dimensional bottom. All retained top coordinates are generated at degree $2^h$. Adjoin $k-1$ independent annihilating generators to get dimension exactly $k+B$. For $B=0$ take a zero-product space.

Periodicity gives $H_a(B)=\theta B+O_a(1)$. A chain of height $h$ contains every shorter height as a subquotient, so arbitrarily long chains already force rate $\theta$.

For the converse consider a sequence as in the statement. We have $h=\theta b+o(b)$, and both nonnegative quantities
\[
 D=h-\log_2 L,\qquad E=b-1-\sum_{j=1}^{h-1}a_{t+j}
\]
are $o(h)$. Call a step $2\le j\le h-1$ good if $b_j=2b_{j-1}$, both endpoint dimensions are exactly their prescribed widths, and no degree strictly between them is occupied. We claim that the number of bad steps is at most
\begin{equation}\label{eq:loss}
 2D/\log_2(4/3)+2E .
\end{equation}
For a nondoubling step put $s_j=b_j-b_{j-1}$, the sibling degree. If $s_j\le b_{j-2}$ then $b_j\le3b_{j-2}$. The losses $\log_2(2b_{i-1}/b_i)$ at steps $j-1,j$ sum to at least $\log_2(4/3)$, and each loss is used at most twice. Otherwise $b_{j-2}<s_j<b_{j-1}$. Such a step has an occupied preceding gap. Each occupied gap can spoil at most its own step and the next, and each oversized endpoint can spoil at most its two incident steps. These gaps and excess dimensions together cost at most $E$, proving \eqref{eq:loss}.

There are therefore runs of good steps of unbounded length. We verify the whole multiplication table on one run. At a good step $j$ the vectors just constructed are bases at both ends. Put $i=t+j-1$. On two lower basis vectors the only matching products have values
\[
 \mu^\ell_{i;u,v,w}(v_{j-1,v},v_{j-1,w})
 =\mu^\ell_{i;u,1,1}(v_{j-1,1},v_{j-1,1})=:W_{u,\ell}
\]
by the coordinate changes in both slots. Since $j<h$, the next parent still provides linear tests $Q_z$ with $Q_z(v_{j,u})=\delta_{zu}v$ for one fixed $v\ne0$. Now $Q_z(W_{u,\ell})=0$ for $z\ne u$. Exact width implies $W_{u,\ell}$ is a multiple of $v_{j,u}$. Since $Q_u(W_{u,\ell})$ is independent of $u$, this multiple depends only on $\ell$ at the given step. The coefficient vector is nonzero because the original sibling has degree $b_{j-1}$ and expands in the lower basis, and the original product is nonzero.

Truncate above the final degree of the run. Two different retained degrees multiply to zero, since their sum is strictly between the larger degree and its double, or exceeds the cutoff. The full components along the run thus form a subalgebra with exactly \eqref{eq:table}. A subclass of rate $\theta$ supplies the required sequence by taking maximizing pairs at increasing budgets, since \eqref{eq:forced} forces their actual excess to approach the budget in ratio. Identities survive grading and subquotients.
\end{proof}

For \eqref{eq:width} the minimum sum of $j$ consecutive widths is $\floor{jq/p}$ by telescoping, with equality for the block beginning at zero. For $B\ge1$ the condition $\floor{(h-1)q/p}\le B-1$ is $h-1<\theta B$. Hence
\begin{equation}\label{eq:balanced}
 H_a(B)=\ceil{\theta B}\qquad(B\ge0).
\end{equation}
A subclass containing a chain of each height at each phase therefore has \eqref{eq:ceil}, with the exact dimensions asserted there. A single phase of a short chain need not give the optimal height at its own budget.

\section{Realizing the rational points}\label{sec:points}

\subsection{A finite list of cubic identities}

We may work with an embedding in $\Prj^{s-1}$ whose point set is cut out by homogeneous quadrics, over every extension of $K$. To see this, choose a Veronese degree $d\ge1$ at least as large as the degrees of the given equations. Use coordinates $Y_\alpha$ indexed by monomials of degree $d$. Impose $Y_\alpha Y_\beta=Y_\gamma Y_\eta$ for equal exponent sums. Distribute the variables of a product into rows of length $d$. The quadrics allow exchanges between any two rows, identifying all products with the same total exponent vector. In particular $Y_\alpha^d=\prod_iY_{d e_i}^{\alpha_i}$, so some $Y_{d e_i}$ is nonzero. On the chart normalizing this coordinate to one, each $Y_\alpha$ is the corresponding monomial in $Y_{(d-1)e_i+e_j}$, by the same exchanges. This gives a regular inverse there. Multiply each input equation by all monomials needed to reach degree $d$, then multiply the resulting linear equations in $Y$ by each coordinate. This is equivalent on points, including over finite fields. Only the point set and its topology are at issue.

Take the widths \eqref{eq:width}. To describe the additional laws, fix any compatible two-vertex product with outer tag $\ell$ and inner tag $m$. Write it as $U_{\ell m}$, for example
\[
 U_{\ell m}=\mu^\ell_{i;u,v,w}\bigl(\mu^m_{i-1;v,b,c}(x,y),z\bigr).
\]
For \emph{every} choice of the remaining indices, in both slots, impose
\begin{equation}\label{eq:stationary}
 U_{\ell m}=U_{m\ell},\qquad
 \sum_{\ell,m}f_{\ell m}U_{\ell m}=0
 \quad\text{for each quadric } f=\sum_{\ell,m}f_{\ell m}Z_\ell Z_m.
\end{equation}
Here $U_{m\ell}$ exchanges only the tags. Any ordered expression for $f$ works by the exchanges, without polarization. Together with \eqref{eq:zero}--\eqref{eq:change} these are the entire list defining $\PP$.

\begin{lemma}\label{lem:constant}
A chain of height at least two lies in $\PP$ exactly when all its coefficient lines are one point $x\in X(K)$.
\end{lemma}
\begin{proof}
Testing two consecutive levels on matching basis vectors gives the minors of the two nonzero coefficient vectors from the exchange identities. Thus consecutive vectors are proportional. At their common projective point the remaining tests are nonzero scalar multiples of $f(x)$ in the chosen coordinates. Conversely these conditions verify every rule on basis inputs, since incompatible evaluations vanish term by term. Multilinearity suffices.
\end{proof}

\subsection{Exhausting the cores}

Let $\CC_x$ be the class generated by the constant-$x$ chains, for all phases and heights. For a fixed base product, the linear combinations of its $s$ tagged versions vanishing on $\CC_x$ are exactly the linear forms annihilating $x$, as is seen at height one. Thus the classes for different points are incomparable.

\begin{proposition}\label{prop:cores}
If $X(K)\ne\varnothing$, the map $x\mapsto\CC_x$ gives the homeomorphism in Theorem~\ref{th:main} and every $\theta$-rate subclass satisfies \eqref{eq:ceil}.
\end{proposition}

\begin{proof}
Each $\CC_x$ has the claimed length function by \eqref{eq:balanced}, and the upper bound for $\EE(a,s)$ gives the same function for $\PP$. Suppose $\UU\subseteq\PP$ has rate $\theta$. For each $H\ge1$ consider
\[
 Z_H=\{x\in X(K):D(t;\underbrace{x,\ldots,x}_{H})\in\UU
                        \text{ for every }t\}.
\]
These sets are closed in $X(K)$. For fixed basis inputs, every identity on a chain gives homogeneous polynomial equations in a single lift of $x$, since a word on $n$ leaves uses $n-1$ tags. They decrease by truncation. Each is nonempty by Theorem~\ref{th:rigidity} and Lemma~\ref{lem:constant}, because a sufficiently long chain contains length-$H$ blocks of all phases.

The ascending chain condition on homogeneous vanishing ideals makes every descending chain of closed sets in $X(K)$ stabilize. Thus some $x$ belongs to every $Z_H$ and $\CC_x\subseteq\UU$. The upper and lower bounds agree at every budget. Applying the same argument inside $\CC_y$ and using incomparability proves criticality of $\CC_y$. This exhausts all cores. The argument uses no projection theorem for rational points.

The preimage of $Z(\WW)$ in \eqref{eq:top} is closed by the same basis tests. Conversely let $g$ be any homogeneous polynomial of positive degree $d$ in the projective coordinates. Take a comb with $d$ internal vertices, phases increasing towards the root and all coordinates one. Replace each monomial of $g$ by a tagging of this comb with the corresponding factors, using the same $d+1$ distinct leaf names. On constant chains its value is zero on mismatched basis inputs and has scalar factor $g(x)$ on matched inputs. Such inputs exist at the appropriate phase and height. Hence its vanishing on $\CC_x$ is exactly $g(x)=0$. Families of these tests recover every relative closed set, including the empty set. Finally, validity of the finitely many linear forms cutting out a line isolates one core in the full-theory topology.
\end{proof}

\begin{example}[Two products]\label{ex:two}
Let $\theta=1$ and $X=\Prj^1$. In this case there are no nontrivial coordinate rules or defining quadrics. The entire presentation consists of exchanging the tags of two nested products in either slot. The core of $[1:\lambda]$ has second product equal to $\lambda$ times the first, and at $[0:1]$ the first product vanishes. Over an infinite field this ambient class is strictly larger than the one generated by the constant chains in \cite[Example 6.4]{Li4}. Indeed, take a noncommutative first product and a zero second product. Both cubic rules hold, whereas the first product is commutative on every constant chain. Section~\ref{sec:trees} describes all identities of the cores. This example realizes a non-Hausdorff spectrum over any infinite field.
\end{example}

\section{The cost of a missing rational point}\label{sec:degree}

We now prove \eqref{eq:arith}. The exchange rule on both input slots lets us vary all tags on a long path and obtain a functional on a commutative polynomial ring. The ranks of its graded pairings count dimensions that cannot be shared between path coordinates.

\subsection{A rank test for points over small extensions}

The matrices below are catalecticants. For the relation between their ranks and finite schemes in Veronese embeddings see \cite{BB,BJ}. Commuting multiplication operators also occur in flat extension results for moment matrices \cite{LM}. We need a point of bounded field degree over the original field. The following direct argument extracts a residue field from three consecutive image spaces. The height threshold is only a sufficient bound.

Let $R=K[Z_1,\ldots,Z_s]$ with $R_h$ its degree-$h$ part, and let $F:R_h\to K$ be a nonzero linear functional. Define a homogeneous ideal $I$ by
\[
 I_j=\{u\in R_j:F(uv)=0\text{ for all }v\in R_{h-j}\}
 \quad(0\le j\le h),\qquad I_j=R_j\quad(j>h).
\]
The ideal property follows by moving a factor to the other side of the pairing. Write $A=R/I$ and $H_j=\dim A_j$. By construction the pairing on $A_j\times A_{h-j}$ is perfect, so $H_j=H_{h-j}$. This formulation uses no differential operators or factorials.

\begin{lemma}\label{lem:ranks}
Suppose the defining quadrics of $X$ belong to $I$. Let $d\ge1$ and $h\ge6sd$. If $H_j<d$ for some $d\le j\le h-d$, then $X$ has a point over an extension of degree $<d$.
\end{lemma}

\begin{proof}
First, for any homogeneous quotient, $H_i\le i$ implies $H_{i+1}\le H_i$. Indeed, with any monomial order the standard monomials form a basis closed under taking divisors. If the implication failed, take $H_i+1\le i+1$ standard monomials of degree $i+1$, joining two when they have a common degree-$i$ divisor. In a component of size $u$ the greatest common divisor has degree at least $i+1-(u-1)$, since adding vertices in spanning-tree order loses at most one factor at each step. Divide the entire component by one common variable. This produces distinct degree-$i$ standard monomials, and different components cannot collide. The resulting count contradicts $H_i$.

Put $r=H_j<d$ and replace $j$ by $h-j$ if needed so that $j\le h/2$. The preceding implication bounds every $H_i$ for $i\ge j$ by $r$, and symmetry gives the bound for the remaining indices. Choose a monomial on which $F$ is nonzero. Some variable $z$ occurs with exponent $m\ge h/s\ge6d$. Thus $z^m\ne0$ in $A$.

For $0\le u\le v\le m$ let
\[
 R(u,v)=\rk(z^{v-u}: A_u\longrightarrow A_v).
\]
These positive ranks are at most $r$ and cannot decrease when the interval $[u,v]$ is shortened, by factorization. The sequence $R(i,m-i)$, $0\le i\le\floor{m/2}$, has $\floor{m/2}+1\ge 3d+1>2r$ terms. It therefore has three consecutive equal entries starting at some $i$. Put $j_0=i$ and $k=m-i-2$. Then $k\ge j_0+2$, and every rank in
\[
 j_0\le u\le j_0+2,\qquad k\le v\le k+2
\]
is the same, by comparison with the largest and smallest intervals.

Let $U_t=z^{k-j_0} A_{j_0+t}\subset A_{k+t}$ for $t=0,1,2$. Every variable sends $U_t$ into $U_{t+1}$ for $t<2$, and
\[
 \dim zU_t=R(j_0+t,k+t+1)=\dim U_{t+1}.
\]
Thus $\phi_t=z^t|_{U_0}:U_0\to U_t$ is an isomorphism. Commutation with $z$ gives
\[
 S_\ell=\phi_1^{-1}Z_\ell|_{U_0}=\phi_2^{-1}Z_\ell\phi_1,\qquad
 \phi_2 S_\ell S_m=Z_\ell Z_m|_{U_0}.
\]
The $S_\ell$ commute and satisfy the defining quadrics. The operator corresponding to $z$ is the identity.

The nonzero module $U_0$ over $D=K[S_1,\ldots,S_s]$ has a simple quotient, isomorphic as a $D$-module to $D/\mathfrak m$ for some maximal ideal $\mathfrak m$. This field extension of $K$ has dimension at most $\dim U_0\le r$. The images of the variables in this field solve all the quadrics, with $z=1$.
\end{proof}

\subsection{Path pairings}

\begin{proposition}\label{prop:degree}
For the list \eqref{eq:zero}--\eqref{eq:change}, \eqref{eq:stationary}, if $e=e_K(X)<\infty$ then
\[
 \log_2 M_\PP(B)=(\theta/e)B+O_{a,s,e}(1).
\]
The estimate also holds with $\Lambda_\PP(k+B,k)$ in place of $M_\PP(B)$, uniformly in $k$. If $e=\infty$ then $M_\PP$ is bounded.
\end{proposition}

\begin{proof}
For $L>1$ take a top word and a path as in Theorem~\ref{th:rigidity}. Fix all sibling evaluations, apply a functional nonzero on the final value, and vary the $h$ tags of the path. Adjacent tags can be interchanged by \eqref{eq:stationary}, including when the path changes sides. Hence the resulting scalar on a tag sequence defines a nonzero linear functional $F$ on degree-$h$ monomials in $R$. The quadric laws give $F(fR_{h-2})=0$ for every defining quadric when $h\ge2$. Thus the ideal just constructed contains all the defining quadrics of $X$, also when $h=1$.

For $1\le j<h$, vary the lower $j$ tags and the output coordinate at the cut. Use as tests all upper tag sequences and the coordinate requested at the next path slot. By \eqref{eq:zero} the matrix is block diagonal in the cut coordinate. By \eqref{eq:change} all diagonal blocks agree. Each block, after deleting repetitions of the same monomial, is the pairing matrix of $F$ at $j$. More explicitly, choose a tag ordering for each monomial. Denote the lower outputs by $V_{u,\alpha}\in G_{b_j}$ and the upper tests by $Q_{v,\beta}\in G_{b_j}^*$, with sibling inputs and final functional fixed. Then
\[
 Q_{v,\beta}(V_{u,\alpha})=\delta_{uv}F(Z^{\alpha+\beta}),
 \qquad |\alpha|=j,\quad |\beta|=h-j.
\]
Thus the direct sum of $a_{t+j}$ copies of the pairing factors through $G_{b_j}$, giving
\begin{equation}\label{eq:rankcost}
 \dim G_{b_j}\ge a_{t+j}H_j.
\end{equation}

If $e$ is finite and $h\ge6se$, Lemma~\ref{lem:ranks} gives $H_j\ge e$ through the interval $e\le j\le h-e$. Thus $B\ge e\bar a h-O_{a,e}(1)$, and $\log_2 L\le h$ proves the upper estimate. Shorter paths are absorbed into the constant. If $X$ has no geometric point, apply the homogeneous Nullstellensatz over $\overline K$. The radical of the ideal generated by the defining quadrics contains every variable. Thus the quotient is zero in all sufficiently high degrees over $\overline K$ and also over $K$, since scalar extension preserves the dimensions of its graded pieces. A nonzero $F$ on such a degree is impossible, bounding $h$.

For the lower estimate take a point over an extension $F'/K$ of degree $e$ and a constant chain of height $h$ over $F'$. Regard it as a $K$-algebra and take the $K$-subalgebra generated by $e_{0,1}$. A complete binary word with nonvanishing tags at every level reaches the top nontrivially. Quotient the top onto a $K$-line retaining this value. Its excess is at most
\[
 1+e\sum_{j=1}^{h-1}a_{t+j},
\]
and length is $2^h$ by the grading. Choosing the largest feasible height gives the lower estimate, also after adjoining annihilating generators.
\end{proof}

\begin{example}[A sharp half-rate bound]\label{ex:half}
With no $K$-point every interior cut has $H_j\ge2$. Indeed fix all but the two tags straddling that cut at their original values. The resulting scalar matrix is nonzero, symmetric and annihilates the quadrics. Rank one would make it $\lambda xx^{\mathsf T}$ for a nonzero $K$-vector $x$ and $\lambda\ne0$, giving a point. It is a submatrix of the cut pairing. Thus for $e=2$ the upper and lower costs agree exactly. The condition $1+2\sum_{j=1}^{h-1}a_{t+j}\le B$ is equivalent to $1+\sum_{j=1}^{h-1}a_{t+j}\le\ceil{B/2}$. With \eqref{eq:width},
\[
 M_\PP(B)=2^{\ceil{\theta\ceil{B/2}}}.
\]
For $\theta=1$ and $X$ given by $Z_1^2+Z_2^2=0$ over $\mathbb R$, this gives $2^{\ceil{B/2}}$ over $\mathbb R$ and $2^B$ over $\mathbb C$ for the same cubic list.

For a purely inseparable example take $K=\FF_2(t)$ and $Z_2^2=tZ_1^2$. The $t$-adic order of a square is even, so there is no $K$-point. Adjoining $\sqrt t$ gives $[1:\sqrt t]$ in degree two. The same half-rate formula applies.
\end{example}

\section{Which identities distinguish product trees?}\label{sec:trees}

\subsection{Sorting the named leaves}

For the classes generated by chains we impose two more rules, in addition to \eqref{eq:zero}--\eqref{eq:change}. They are the input interchange
\begin{equation}\label{eq:swap}
 \mu^\ell_{i;u,v,w}(x,y)=\mu^\ell_{i;u,w,v}(y,x)
\end{equation}
and the exchange of the middle grandchildren
\begin{equation}\label{eq:medial}
\begin{aligned}
 &\mu^\ell_{i;u,v,w}
   \bigl(\mu^m_{i-1;v,b,c}(x,y),\mu^n_{i-1;w,d,e}(z,t)\bigr)\\
 &\qquad =
 \mu^\ell_{i;u,v,w}
   \bigl(\mu^m_{i-1;v,b,d}(x,z),\mu^n_{i-1;w,c,e}(y,t)\bigr).
\end{aligned}
\end{equation}
Each required input coordinate moves with its subtree. Tags stay at the three displayed internal positions. Both rules hold on \eqref{eq:table}, since a nonzero evaluation of the second requires all four inputs at the same level, and the two inner tag factors refer to that same level. With one phase, coordinate and tag these are commutativity and mediality. For finite bases involving the medial law on groupoids see \cite{Kelly}.

For a coherent word on $n\ge2$ named leaves, record
\begin{equation}\label{eq:data}
 \mathcal D=\bigl(i,u;(d_1,b_1),\ldots,(d_n,b_n)\bigr),
\end{equation}
where $i$ is the root input phase, $u$ its output coordinate, and $d_j,b_j$ are the depth and required coordinate of the $j$th named leaf. The root has depth zero.

\begin{lemma}[Alignment and separation]\label{lem:sort}
Modulo the four structural rules \eqref{eq:zero}, \eqref{eq:change}, \eqref{eq:swap}, \eqref{eq:medial}, every word with data $\mathcal D$ can be put on a single chosen shape with fixed named leaves and all internal edge coordinates one. Only the internal tags remain to be specified. On any family of chains a common multilinear identity splits into separate identities for each $\mathcal D$, after deleting incoherent terms.
\end{lemma}

\begin{proof}
The rules permit any permutation of the subtrees rooted at a fixed depth. At depth one use \eqref{eq:swap}. For a transposition at greater depth, siblings can again be exchanged directly. Otherwise bring their two parents to sibling positions by induction. Within those parents use input interchanges to arrange the two chosen children at the middle positions. Apply \eqref{eq:medial} and undo the preliminary moves. The coordinates required by the chosen children have traveled with them. The output coordinates of their parents have stayed unchanged, so the inverse moves are valid.

At each depth the leaf names there are prescribed. The number of internal positions there equals twice the preceding internal count minus the number of leaves at this depth, starting with one internal root. Working from the root down, place the leaves in their chosen slots and leave the remaining subtrees for the next step. Then use \eqref{eq:change} to normalize all internal coordinates. This argument requires no uniqueness assertion about the resulting tags.

For separation, evaluate on any basis tuple of any chain. In a nonzero term the output degree is the sum of the input degrees, independent of the tree. Since the degrees are $2^j$, this determines a unique output level $H$. For each leaf the input level plus its depth must equal $H$. Thus all nonzero terms have the same named depths, root phase and leaf coordinates. Projecting onto the coordinate $u$ separates the remaining datum. Multilinearity completes the argument.
\end{proof}

Conversely one can test any data set on a sufficiently long chain of the appropriate phase. Choose $H\ge\max d_j$ and $t$ with $t+H-1=i$, and substitute $e_{H-d_j,b_j}$ for leaf $j$. The expected output degree is $2^H$ because $\sum_j2^{-d_j}=1$ by binary splitting. The scalar at the output is exactly the product of the tag coefficients at the prescribed levels.

\subsection{An obstruction in degree four}

\begin{proposition}\label{prop:four}
For a class generated by any family of chains containing a chain of height at least two, no multilinear basis of degree at most three exists, even on finite-dimensional algebras.
\end{proposition}

\begin{proof}
Let $A$ be such a chain. Let $B$ be the two-dimensional commutative algebra on $e,f$ with $e^2=f^2=f$ and $ef=0$. On $A\ot B$ use each product of $A$ tensored with the multiplication of $B$. By Lemma~\ref{lem:sort} every identity of the class splits according to the named leaf depths. Through degree three these depths determine the unordered tree with its named leaves, since at degree three the unique shallow leaf specifies the pairing. On pure tensors all terms of each group therefore have the same $B$-factor. Hence $A\ot B$ satisfies every multilinear identity of the class through degree three.

Choose coherent coordinates and tags giving a nonzero evaluation of \eqref{eq:medial} on two successive levels of $A$. For the four inputs use second factors $e,e,f,f$, respectively. The two second factors of the outputs are $(ee)(ff)=f$ and $(ef)(ef)=0$. Thus the quartic identity fails. This works in characteristic two as well.
\end{proof}

\begin{remark}[Allowing repeated variables]\label{rem:all}
The same lower bound holds for arbitrary polynomial identities, including terms with repeated variables or different degrees. In fact, suppose a finite-dimensional $A$ satisfies all multilinear identities of a class $\VV$ through degree $D$. Take the ideal $J=(t)$ in $K[t]/(t^{D+1})$ and tensor each product on $A$ with multiplication on $J$. Then $A\ot J$ belongs to $\VV$. For each multilinear defining identity the second factors agree on pure tensors and vanish above degree $D$. For any polynomial identity of $\VV$ through degree $D$, evaluate at $a_i\ot t$. The independent coefficients of $t,\ldots,t^D$ recover the homogeneous components of the evaluation on $A$, all zero. Thus permitting arbitrary polynomial bases cannot lower a degree bound, over any field. It is essential here that the polynomial identities hold throughout the class.
\end{remark}

\begin{corollary}\label{cor:pointbasis}
The least basis degree of each $\CC_x$ in Proposition~\ref{prop:cores} is four.
\end{corollary}
\begin{proof}
Normalize the point so $x_{\ell_0}=1$. Impose $\mu^\ell_{i;u,v,w}=x_\ell\mu^{\ell_0}_{i;u,v,w}$ as identities in two variables. For the remaining tag impose the four structural rules. Every coherent term now reduces to one word for each data set. That word evaluates nontrivially on the prescribed test tuple above. Separation proves completeness, and Proposition~\ref{prop:four} proves optimality.
\end{proof}

This completes the proof of Theorem~\ref{th:main} together with Propositions~\ref{prop:cores} and~\ref{prop:degree}. In particular, a class defined entirely in degree three can have every one of its critical cores require degree four.

\section{Multiplication of sections on a tree}\label{sec:sections}

We now work over an algebraically closed field of arbitrary characteristic. Let $C$ be a smooth projective integral curve of genus $g$. For a line bundle $A$ write $V(A)=H^0(C,A)$ and denote tensor products of line bundles by juxtaposition. We require degree at least $2g+1$ for the line bundles assigned to vertices. Such bundles are very ample. We use Riemann--Roch and Serre duality on curves \cite{Stacks}.

\begin{theorem}[Local section relations]\label{th:sections}
Assign a line bundle $A_v$ as above to every vertex $v$ of a finite nonempty tree $\Gamma$. Multiplication gives a surjection
\begin{equation}\label{eq:mult}
 \pi_\Gamma:\bigotimes_{v\in\Gamma} V(A_v)\ \longrightarrow\
 V\biggl(\prod_{v\in\Gamma} A_v\biggr).
\end{equation}
Its kernel is the sum, over connected subtrees $U$ with two or three vertices, of
\[
 \ker\pi_U \ \otimes\! \bigotimes_{v\notin U} V(A_v),
\]
with factors placed at their original vertices. If all degrees are at least $2g+2$, the edges alone suffice.
\end{theorem}

Locality matters here. Two vertices at the same depth in a binary tree need not be adjacent. The theorem allows all relations to be used on connected configurations, so they can be inserted directly into tree words.

\subsection{Two multiplication estimates}

For a globally generated line bundle $A$ write
\[
 0\longrightarrow M_A\longrightarrow V(A)\ot\OO_C
       \longrightarrow A\longrightarrow0 .
\]
We recall the slope argument for kernel bundles, closely related to Ein and Lazarsfeld \cite[Proposition 3.2]{EL}. A vector bundle has slope equal to degree divided by rank. Semistability means that every nonzero quotient bundle has slope at least that of the bundle, equivalently every nonzero subbundle has slope at most that of the bundle.

\begin{lemma}\label{lem:semi}
If $\deg A=d\ge2g+1$, then $M_A$ is semistable of slope $-d/(d-g)$.
\end{lemma}
\begin{proof}
Put $E=M_A^\vee$ and $r=d-g$. Then $E$ is globally generated of rank $r$ and degree $d$, and $H^0(E^\vee)=0$ by the evaluation sequence. Any nonzero quotient bundle $Q$ of rank $u$ is globally generated and has $H^0(Q^\vee)=0$. There are $u+1$ sections generating $Q$ everywhere. Indeed at each fixed point the tuples failing to span have codimension two, by surjective evaluation and the rank bound for $u$ by $u+1$ matrices. Varying the point adds at most one to the dimension of that incidence set. The dual sequence of such a generating tuple is
\[
 0\longrightarrow Q^\vee\longrightarrow \OO_C^{u+1}
        \longrightarrow\det Q\longrightarrow0 .
\]
Thus $h^0(\det Q)\ge u+1$. If $H^1(\det Q)=0$, Riemann--Roch gives $\deg Q\ge u+g$. Otherwise Clifford's inequality gives $\deg Q\ge2u$. For the latter inequality one can multiply sections of $\det Q$ and $\omega_C\ot(\det Q)^{-1}$. Choosing bases of distinct orders at one point in each space gives at least the sum of the two dimensions minus one distinct orders of products in $V(\omega_C)$. Duality and Riemann--Roch now give the asserted inequality. In either case $\deg Q/u\ge1+g/r$, since $u\le r$ and $r>g$. Dualizing proves the lemma.
\end{proof}

\begin{lemma}\label{lem:vanish}
For $\deg B,\deg P\ge2g+1$, one has $H^1(M_B\ot P)=0$. If in addition $\deg A\ge2g+2$, then
\[
 H^1(M_P\ot M_B\ot A)=0.
\]
Consequently multiplication $V(P)\ot V(B)\to V(PB)$ is surjective, as is
\begin{equation}\label{eq:lift}
 V(P)\ot H^0(M_B\ot A)\longrightarrow H^0(M_B\ot AP).
\end{equation}
\end{lemma}
\begin{proof}
A nonzero map between semistable bundles requires the source slope to be at most the target slope, since its image is a quotient of the source and its saturation is a subbundle of the target. Each $M_B$ has slope strictly greater than $-2$. Duality reduces the first vanishing to maps $M_B\to\omega_C P^{-1}$, whose target has degree at most $-3$. The second reduces to maps
\[
 M_P\longrightarrow M_B^\vee\ot\omega_C A^{-1}.
\]
The target is semistable of slope strictly less than $2+(2g-2)-(2g+2)=-2$. This comparison avoids any assumption about semistability of tensor products in positive characteristic. Tensor the evaluation sequence of $B$ by $P$ and that of $P$ by $M_B\ot A$ to obtain the two surjections.
\end{proof}

\subsection{Removing a leaf}

\begin{proof}[Proof of Theorem~\ref{th:sections}]
Ordinary multiplication is surjective by iteration of Lemma~\ref{lem:vanish}. For the kernel assertion start with at most three vertices, where the full tree is among the allowed subtrees unless the kernel is zero. For at least four vertices delete a leaf with bundle $B$. Write $C_1$ for the bundle at its neighbor and $C_2$ for the bundle at a second vertex adjacent to that neighbor. Set $A=C_1C_2$, and let $P$ be the product of all remaining bundles other than $B,C_1,C_2$. Then $\deg A\ge2g+2$ and $\deg P\ge2g+1$.

First multiply the factors of the tree with the leaf removed. The kernel of this step is generated by induction, since the smaller tree is connected. The remaining kernel in $V(PA)\ot V(B)$ is $H^0(M_B\ot PA)$. By \eqref{eq:lift} it comes from $V(P)\ot H^0(M_B\ot A)$. Lift $V(P)$ to the tensor product of its factors. Lift $H^0(M_B\ot A)$, the kernel for $A,B$, along the surjection $V(C_1)\ot V(C_2)\to V(A)$ in the first factor. Each such lift belongs to the three-vertex kernel for $C_2,C_1,B$. Subtracting these lifts leaves a tensor in the smaller kernel tensored with $V(B)$, as required. The reverse inclusion follows from multiplication.

When every degree is at least $2g+2$, take $A=C_1$ alone and let $P$ comprise the other vertices of the smaller tree. The same induction starts with two vertices and uses only the last edge.
\end{proof}

\subsection{Orbit chains and the finite basis}

Fix a line bundle $L$ of degree $d\ge2g+1$, a basis $s_1,\ldots,s_s$ of $V(L)$ with $s=d+1-g$, and an automorphism $T$ of $C$. Write $c(x)=[s_1(x):\cdots:s_s(x)]$ in a trivialization of $L_x$. For any widths $a$ let $\VV_T$ be the class generated by the chains
\begin{equation}\label{eq:orbits}
 D\bigl(t;c(x),c(Tx),\ldots,c(T^{h-1}x)\bigr)
 \qquad (x\in C(K),\ t\in\ZZ/p\ZZ,\ h\ge1).
\end{equation}
The parameters advance by $T$ towards the root. Depth increases in the opposite direction, so put $L_j=(T^{-j})^*L$.

Let $\mathfrak D_n$ be the set of tuples of depths of $n$ named leaves of full binary trees. For $n\ge2$ put
\begin{equation}\label{eq:profile}
 P_a(n)=\sum_{(d_1,\ldots,d_n)\in\mathfrak D_n}
       \sum_{i\in\ZZ/p\ZZ}a_{i+1}\prod_{\nu=1}^n a_{i+1-d_\nu}.
\end{equation}
Let $\mathcal R_a(n)$ be the set of records on these leaves, with $S_n$ permuting the names. Then $P_a(n)$ counts exactly the records \eqref{eq:data}, since every choice can be completed with internal coordinates one.

Write $K[\mathcal R_a(n)]$ for the vector space with this set as basis and the induced permutation action.

\begin{theorem}[Quartic basis and multilinear quotients]\label{th:curve}
The least basis degree of $\VV_T$ is four. It has $M(B)=\Lambda(k+B,k)=2^{H_a(B)}$ and $k_{\VV_T}(B)=1$. For every $n\ge2$ there is an isomorphism of $K[S_n]$-modules
\begin{equation}\label{eq:module}
 \mathcal M_n(\VV_T)\cong K[\mathcal R_a(n)]^{\oplus (d(n-1)+1-g)} .
\end{equation}
Consequently
\begin{equation}\label{eq:codim}
 c_n(\VV_T)=\bigl(d(n-1)+1-g\bigr)P_a(n)\qquad(n\ge2).
\end{equation}
Thus both the length profile and the isomorphism type in each degree are independent of $T$ and of the choice of $L$ of the indicated degree.
\end{theorem}

Here is the finite list. Use the four structural rules of Section~\ref{sec:trees}. For each coherent ordered tree with two or three internal vertices, fix all phase and coordinate labels and give its leaves distinct names. At an internal vertex $v$ of depth $j(v)$ identify the tag space with $V(L_{j(v)})$ by pullback of the chosen basis. Impose a basis of the kernel
\begin{equation}\label{eq:sectionmap}
 \bigotimes_{v\ {\rm internal}} V(L_{j(v)})
 \longrightarrow V\biggl(\prod_{v\ {\rm internal}} L_{j(v)}\biggr).
\end{equation}
A pure basis tensor means the word with those tags, extended linearly. Thus the procedure needs only matrices on at most $s^3$ input columns. For two vertices the map on original tags is $u\ot v\mapsto u\,(T^{-1})^*v$. For three vertices the depth lists are $(0,1,2)$ and $(0,1,1)$, with the latter giving two copies of the same pullback (Figure~\ref{fig:two}).

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=8.2mm,y=7.4mm,draw=ink,thick,
 op/.style={circle,inner sep=0pt,minimum size=13pt,fill=ink,text=white,font=\small},
 leaf/.style={circle,inner sep=0pt,minimum size=3pt,fill=ink}]
\draw (-1.3,-1)--(0,0)--(1.3,-1)--(.4,-2) (1.3,-1)--(2.2,-2)
      --(1.5,-3) (2.2,-2)--(2.9,-3);
\node[op] at (0,0){0}; \node[op] at (1.3,-1){1}; \node[op] at (2.2,-2){2};
\foreach \x/\y in {-1.3/-1,.4/-2,1.5/-3,2.9/-3} \node[leaf] at (\x,\y){};
\node at (.8,-3.68) {\small $L_0 L_1 L_2$};
\begin{scope}[xshift=78mm]
\draw (-2.3,-2.5)--(-1.5,-1.25)--(0,0)--(1.5,-1.25)--(2.3,-2.5)
      (-.7,-2.5)--(-1.5,-1.25) (.7,-2.5)--(1.5,-1.25);
\node[op] at (0,0){0}; \node[op] at (-1.5,-1.25){1}; \node[op] at (1.5,-1.25){1};
\foreach \x in {-2.3,-.7,.7,2.3} \node[leaf] at (\x,-2.5){};
\node at (0,-3.68) {\small $L_0 L_1^2$};
\end{scope}
\end{tikzpicture}
\caption{The two four-leaf shapes up to input interchanges. A number is the depth of an operation. The bundle below each tree is the target bundle for its section product.}
\label{fig:two}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{th:curve}]
For a fixed record on $n\ge2$ leaves, choose one aligned shape from Lemma~\ref{lem:sort}. Its vector space of tags is the source of \eqref{eq:sectionmap}. On a matching basis tuple, with root parameter $x_0$, the output scalar is the value of the section at $x_0$ in the induced trivialization. Changing lifts multiplies every term for the given record by the same nonzero factor because all internal counts at each depth are fixed. Mismatched tuples give zero. The root parameter can be prescribed arbitrarily because $T$ is invertible. Thus vanishing is precisely membership in the kernel, since $C(K)$ is dense and $C$ is reduced.

For clarity, let $W$ be the direct sum of these tensor spaces, one for each record. Let $J_n$ denote the multilinear consequences in degree $n$ of the proposed list, using linear combinations, substitutions and word contexts. We have surjections
\[
 W\longrightarrow F_n/J_n\longrightarrow F_n/\Id_n(\VV_T)
\]
by alignment and validity. Separation shows that the composite kernel is the direct sum of the kernels of \eqref{eq:sectionmap}. The internal vertices themselves form a connected tree. Apply Theorem~\ref{th:sections} to this tree. Each required relation involves a connected set of two or three internal vertices. Cut off everything above its upper vertex and substitute the hanging subtrees into its open inputs. The local map at depth $j$ is the pullback of the listed map by $T^{-j}$, hence has the same coefficient kernel in the transported bases. Inserting the local identity in its original context therefore realizes that summand of the kernel. This proves that the whole composite kernel already dies in $F_n/J_n$, proving completeness.

For each record $D$, let $m_j(D)$ count its internal vertices at depth $j$. These counts are determined by the leaf depths. By the kernel calculation and surjectivity, the quotient for $D$ identifies with
\[
 W_D=V\biggl(\prod_{j\ge0} L_j^{\,m_j(D)}\biggr)
\]
by sending a tagged word to the product of its pulled-back sections. This description also applies before alignment. The moves on coherent words in Lemma~\ref{lem:sort} preserve the multiset of tags at each depth. The bundle has degree $d(n-1)$, so Riemann--Roch gives $\dim W_D=d(n-1)+1-g$.

A permutation $\pi$ changes the leaf names and sends the record $D$ to $\pi D$. It leaves all tags and their depths unchanged. Under the displayed identification it therefore sends a section in $W_D$ to the same section in $W_{\pi D}$. In particular the stabilizer of a record acts trivially on its summand. Choose one basis of the common section space on each orbit of records. Each basis index gives one copy of the permutation module on that orbit. Summing over the orbits gives \eqref{eq:module} and \eqref{eq:codim}. This argument applies even if the characteristic divides $n!$.

The length formula follows from Theorem~\ref{th:rigidity} and the presence of every height and phase. Proposition~\ref{prop:four} gives the lower bound on basis degree.
\end{proof}

\section{One core or a curve of cores}\label{sec:dynamics}

Theorem~\ref{th:curve} computes the invariants using the generating chains. To decide criticality we must also control the chains recovered from an arbitrary subclass. An identity holding on infinitely long orbit patterns may impose no condition at the top of a very short chain. The following observation handles this boundary.

\begin{lemma}[Discarding the top of a chain]\label{lem:trim}
There is a constant $b$ depending only on the embedded curve and $T$ such that, if $D(t;z_0,\ldots,z_{h-1})\in\VV_T$ and $h>b$, then
\[
 (z_0,\ldots,z_{h-b-1})=(c(x),c(Tx),\ldots,c(T^{h-b-1}x))
\]
for some $x\in C(K)$. In particular a bi-infinite sequence all of whose finite chains lie in $\VV_T$ is an actual orbit.
\end{lemma}
\begin{proof}
Choose finite homogeneous equations for the embedded curve and bihomogeneous equations for the graph $\{(c(x),c(Tx)):x\in C(K)\}$ in the product of projective spaces. Choose $b\ge1$ so $2^b$ bounds each total degree for the curve and each entry of every bidegree for the graph.

Suppose a tested point or consecutive pair in the stated prefix violates an equation. Start a complete binary tree at the lower of the tested levels. If $j$ is the upper tested index, put the root operation at $j+b$. This fits because $j\le h-b-1$. At each tested level there are at least $2^b$ internal vertices. In fixed slots there distribute the factors of each monomial of the equation as tags, keeping all phases coherent and all coordinates one. The same slots suffice for every term by homogeneity in each group. Fill each unused slot with a fixed tag nonzero on the corresponding coefficient vector of the chain under test.

The resulting linear combination, using distinct leaf variables, vanishes on every generating orbit chain. In a matching assignment the tested coordinates lie on the curve or on its graph, and the other slots give a common scalar factor. On the chain under test, use the first basis vector of the starting level for all leaves. The equation is nonzero and all filling factors are nonzero, a contradiction. The graph equations and injectivity of the embedding now give the assertion.
\end{proof}

\Needspace{14\baselineskip}
\begin{theorem}\label{th:orbits}
Let $E$ be an elliptic curve over an algebraically closed field, $L$ a line bundle of degree $d\ge3$, and $T(x)=x+P$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $P$ has infinite order, $\VV_T$ is critical and admits no periodic bi-infinite chain of coefficient lines.
\item If $P=O$, the critical spectrum of $\VV_{\id}$ is $E(K)_{\rm Zar}$.
\item If $P$ has finite order $m$, the cores are indexed by the orbits of
\[
 R(t,x)=(t+1,x+P)\quad\text{on }(\ZZ/p\ZZ)\times E(K).
\]
The core of an orbit is generated by the chains \eqref{eq:orbits} starting in that orbit, at all heights. Each translation orbit on $E(K)$ gives $\gcd(p,m)$ cores.
\end{enumerate}
In each case the rate is $1/\bar a$.
\end{theorem}

\begin{proof}
For (i), a same-rate subclass $\UU$ contains arbitrarily long chains by Theorem~\ref{th:rigidity}, and hence arbitrarily long orbit chains by Lemma~\ref{lem:trim}. Fix $H$ and an initial phase $t$. The points $x$ whose height-$H$ orbit chain at phase $t$ belongs to $\UU$ form a closed subset of $E$. In local trivializations the basis equations are polynomial vanishing tests in the lifted coefficients. Changing the lifts gives isomorphic chains, so the tests glue. Equivalently one can use the sections of \eqref{eq:sectionmap}.

A long orbit chain contains arbitrarily many starts of phase $t$ for height-$H$ blocks. Their initial points are distinct, since two such starts differ by a nonzero multiple of $pP$. Thus this closed subset is infinite. On an integral projective curve every proper closed subset is finite, so it is all of $E$. This holds at every height and phase, giving $\UU=\VV_T$. Periodicity of a bi-infinite sequence would imply $x+nP=x$ for some $n>0$ by Lemma~\ref{lem:trim}.

For (ii), the generating chains are exactly the constant chains on $E$. They satisfy the cubic presentation of Section~\ref{sec:points} whenever that embedding is defined by quadrics, but no such hypothesis is necessary. Lemma~\ref{lem:trim} gives arbitrarily long constant chains in any same-rate subclass. The descending closed sets and the comb tests of Proposition~\ref{prop:cores} now give exactly the single-point cores and the asserted topology.

For (iii), write $\CC_Y$ for the class associated with an $R$-orbit $Y$. In a same-rate subclass, the allowed pairs $(t,x)$ for orbit chains of height $H$ form a closed set in the disjoint union of $p$ copies of $E(K)$, by the tests in (i). These sets are nonempty by trimming, and nested by truncation. Noetherianity provides a pair allowing every height. Taking intervals gives every forward iterate with every height, hence all of its finite orbit. The subclass therefore contains some $\CC_Y$.

Every $R$-orbit meets phase zero. Distinct orbits have disjoint finite slices there. Take a homogeneous form vanishing on one slice and nonzero at a point of the other. Use the single-level test of Lemma~\ref{lem:trim} with bottom operation of phase zero and sufficient height to accommodate the form. Every matching evaluation in the first orbit then uses the phase-zero slice at that level. In the other orbit choose the corresponding block and nonvanishing filling tags. This separates the classes in either direction. Each has rate $1/\bar a$ by its arbitrarily long chains, so they are precisely the cores.

Over a translation orbit of size $m$, there are $pm$ pairs, and each $R$-orbit has size $\operatorname{lcm}(p,m)$. This gives the count. For instance, when $p=m=2$ even two equal widths leave two distinct choices of the point at phase zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:pair}]
Take
\[
 E:\ y^2=x^3-2,\qquad P=(3,5),\qquad L=\OO_E(3O)
\]
over $\QQ$ and extend scalars. The curve is smooth with the point at infinity $O$ as origin. The tangent slope at $P$ is $27/10$, giving $x(2P)=129/100$. Since a rational torsion point other than $O$ has integral coordinates on this model, Nagell--Lutz excludes torsion for $2P$ and hence for $P$ \cite{Silverman}. Compare translation by $P$ with the identity using the same section basis $1,x,y$ and the same balanced widths. These three sections have distinct pole orders $0,2,3$ at $O$. Theorem~\ref{th:orbits} distinguishes the spectra. Theorem~\ref{th:curve} gives the common law \eqref{eq:ceil}, the module isomorphisms \eqref{eq:module} and $c_n=3(n-1)P_a(n)$ for $n\ge2$. Both degree-one modules are trivial of dimension one. At rate one take $p=q=1$, so there are three operations.
\end{proof}

\begin{example}[Distinguishing the kernels]\label{ex:witness}
At rate one denote the products for the sections $1,x,y$ by $\mu_1,\mu_x,\mu_y$. Consider
\[
 \mu_1(\mu_x(a,b),c)-\mu_x(\mu_1(a,b),c).
\]
For $T=\id$ this vanishes on every generating chain. For translation by $P$, take the two-step block starting at $P$, use lifts $(1,x,y)$ and put $a=b=e_{0,1}$, $c=e_{1,1}$. The result is
\[
 \bigl(x(P)-x(2P)\bigr)e_{2,1}=\tfrac{171}{100}e_{2,1}.
\]
Thus the two subspaces of identities in $F_3$ differ, although their quotients are isomorphic as $S_3$-modules.
\end{example}

\begin{example}[Checking the first codimensions]
At rate one with $a_0=1$, the factor $P_a(n)$ is just the number of named depth profiles. At four leaves the balanced tree contributes one profile and the depths $(1,2,3,3)$ give twelve assignments. At five leaves the multisets
\[
 (1,2,3,4,4),\qquad (1,3,3,3,3),\qquad (2,2,2,3,3)
\]
give $60+5+10=75$. These lists follow by splitting at the root into subtrees with leaf counts $1+4$ or $2+3$. Thus $c_4=9\cdot13$ and $c_5=12\cdot75$, as in the introduction. For a transposition at four leaves the balanced profile and two assignments of the other profile are fixed. Its trace on the quotient is $9(1+2)=27$ in both examples.
\end{example}

\begin{example}[Why include three adjacent operations?]
Take the same cubic curve and $T=\id$. At two vertices the product map on tags has rank six. Its three relations are exactly the exchanges of two tags, since the products $1,x,y,x^2,xy,y^2$ are independent. On a connected tree of three vertices, these exchanges leave the ten unordered triples of tags. But the section space has dimension nine. In the order of the three vertices, the missing relation is
\[
 1\ot y\ot y - x\ot x\ot x + 2(1\ot1\ot1).
\]
It is zero after multiplication and nonzero modulo exchanges. Thus in Theorem~\ref{th:sections} the edge assertion alone need not extend to degree $2g+1$. This is a restriction on the section calculation, separate from the obstruction to a cubic identity basis in Proposition~\ref{prop:four}.
\end{example}

\section{Basis degree on a finite orbit}\label{sec:reduction}

We now take $p=a_0=1$, keeping the three operations of the rate-one example. We identify $(0,x)$ with $x$ in the orbit notation. A finite orbit imposes additional equations on sections. We can estimate the least degree needed to express them from both sides.

\begin{proposition}\label{prop:finite}
Over an algebraically closed field, let $E$ be an elliptic curve embedded by a degree-three bundle. Let $Y$ be an orbit of size $m$ under a translation of order $m$. For widths $p=a_0=1$, the least multilinear basis degree $b(Y)$ of $\CC_Y$ satisfies
\begin{equation}\label{eq:orbitcost}
 \max\{4,1+\ceil{m/3}\}\le b(Y)\le\max\{4,2+\ceil{m/3}\}.
\end{equation}
If $m\equiv1\pmod 3$, the lower bound is attained.
\end{proposition}

\begin{proof}
For each record on $n\ge2$ leaves, the common identities on $Y$ amount to vanishing on $Y$ of the output section in \eqref{eq:sectionmap}. Indeed every root parameter in $Y$ is available at every required height. Its line bundle has degree $3(n-1)$. If this is less than $m$, a section vanishing at the $m$ distinct points must vanish identically. Hence every identity through any such degree already holds on $\VV_T$. This larger class is distinct by the separation in Theorem~\ref{th:orbits}. Together with Proposition~\ref{prop:four} this proves the lower bound.

Set $r=1+\ceil{m/3}$. Take the basis of $\VV_T$ and a vector space basis of the identities of $\CC_Y$ in each degree through $r+1$. In a larger tree choose a connected set of $r$ internal vertices containing the root, for example an initial segment in breadth-first order. Write $A$ for the product of the corresponding line bundles and $B$ for the product on the remaining vertices. Let $D_Y=\sum_{y\in Y}y$ as a divisor. Then $\deg A(-D_Y)=3r-m\ge3$ and $\deg B\ge3$. Lemma~\ref{lem:vanish} gives a surjection
\[
 V(A(-D_Y))\ot V(B)\longrightarrow V(AB(-D_Y)).
\]
View the first factor as a section in $V(A)$ via $A(-D_Y)\hookrightarrow A$. It lifts by section multiplication to a tag tensor on the chosen rooted subtree, giving an identity on $Y$ with $r+1$ leaves. Every second factor lifts to the remaining vertices by ordinary multiplication. Inserting the latter subtrees into the former identity realizes the product. After subtracting a sum of these lifts only a whole-curve relation remains, already covered by Theorem~\ref{th:curve}. This proves the upper bound.

When $m\equiv1\pmod 3$, repeat the argument with $r=\ceil{m/3}$. Now $F=A(-D_Y)$ has degree two. Riemann--Roch gives $h^0(F)=2$ and $h^0(F(-x))=1$ for every $x$, so $F$ is generated by its two sections. Its evaluation sequence has kernel $F^{-1}$ by determinants. Tensoring by $B$ gives the required surjection because $\deg(BF^{-1})>0$ implies $H^1(BF^{-1})=0$. Thus degree $\max\{4,r+1\}$ suffices.
\end{proof}

\begin{theorem}[One integral list]\label{th:reduction}
There is a single finite list of integral multilinear identities of degree at most four in three products whose class over $\overline{\QQ}$ is critical of rate one. Outside finitely many primes $\ell$, over $\overline{\FF}_\ell$ the very same list has $M(B)=\Lambda(k+B,k)=2^B$. Every core there has finite basis degree, but the minimum of these degrees tends to infinity as $\ell$ tends to infinity.
\end{theorem}
\begin{proof}
Use the rational data in the proof of Theorem~\ref{th:pair}. We verify specialization of a finite list, since in general an entire identity theory cannot simply be reduced coefficient by coefficient. In addition to the integral structural rules we need bases of the kernels of \eqref{eq:sectionmap} only for the depth lists $(0,1),(0,1,1),(0,1,2)$.

On the affine chart write the basis as $1,x,y$. For depth $j$ use these three functions at the translated point $Q-jP$, $Q=(x,y)$. These are rational trivializations on a common dense open set. For one backward step use
\[
 \lambda=(y+5)/(x-3),\qquad x'=\lambda^2-x-3,\qquad
 y'=\lambda(x-x')-y .
\]
Applying this formula twice suffices. Equivalently, for the second pullback subtract $2P=(129/100,-383/1000)$ in one step. Multiply all columns of each section map by a common nonzero denominator and reduce using $y^2=x^3-2$. The coefficients of $x^u$ and $x^uy$ give rational matrices with the exact kernels, since these monomials are independent and clearing denominators is injective. Choose rational kernel bases and clear their denominators in the corresponding identities.

Exclude primes of bad reduction, those where a required denominator becomes identically zero, and those at which a chosen nonzero maximal minor of a matrix or of its kernel basis vanishes. There are only finitely many. The group law still describes the pullbacks on a dense open set at every remaining prime. The matrices have the same ranks there, since the larger minors vanish identically. The reduced basis vectors remain independent in each kernel and span it by dimension. Thus Theorem~\ref{th:curve} identifies the class of the specialized list over the algebraic closure.

The reduced rational point belongs to the finite group $E(\FF_\ell)$. Let $m_\ell$ be its order. For each fixed positive $j$, the rational point $jP$ differs from $O$, so these two points have different reductions at all but finitely many good primes. This follows by taking integral projective coordinates and a nonzero cross minor, using compatibility of reduction with the group law \cite{Silverman}. Applying this to $1\le j\le M$ for each fixed $M$ gives $m_\ell\to\infty$. All translation orbits over the algebraic closure have size $m_\ell$. Theorem~\ref{th:orbits} and \eqref{eq:orbitcost} give the result.
\end{proof}

By \eqref{eq:module} the same permutation sets and multiplicities describe the ambient multilinear quotients in every retained characteristic. In particular all their dimensions are preserved. The degrees in \eqref{eq:orbitcost} measure the extra identities needed to select a single critical core.
\clearpage
\pdfbookmark[1]{Funding and AI use declaration}{declarations}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\pdfbookmark[1]{References}{bibliography}
\renewcommand{\bibfont}{\small\raggedright}

\end{document}